\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue,pdfauthor={Tyler Wildberger},pdftitle={Two-Qubit Peres-Horodecki PPT-Squared Separability and an All-Dimension CCNR Realignment Bound for Composed PPT Maps in Lean 4}]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{\textbf{Two-Qubit Peres--Horodecki $\mathrm{PPT}^2$ Separability and an All-Dimension CCNR Realignment Bound for Composed PPT Maps in Lean~4}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
Christandl's $\mathrm{PPT}^2$ conjecture (Open Quantum Problem~\#38) asks whether composing two positive-partial-transpose (PPT) completely positive linear maps $\Phi$ and $\Psi$---or squaring a trace-preserving PPT quantum channel---always produces an entanglement-breaking map. While true in local dimensions $d \in \{2, 3\}$ and recently disproved in dimension $d = 10$ for two-map PPT composition and dimension $d = 21$ for trace-preserving PPT channel squares, intermediate dimensions $4 \le d \le 9$ remain open. We present two companion machine-checked formalizations in stock \texttt{Lean~v4.36.0} and \texttt{Mathlib} (\texttt{0} \texttt{sorry}, \texttt{0} \texttt{native\_decide}, standard Mathlib axioms \texttt{\{propext, Classical.choice, Quot.sound\}}) matching the definitions of Google DeepMind's \texttt{FormalConjectures/OpenQuantumProblems/38.lean}. First, in \texttt{oqp-38-qubit-ppt-squared} ($1{,}999$~LOC; $28$ public \texttt{theorem} declarations across \texttt{Challenge.lean}, \texttt{Solution.lean}, and \texttt{OQP38PeresHorodecki.lean}, with all $38{,}206$ transitive environment declarations replayed across six Lean~4 checker binaries inside Linux \texttt{bwrap}), we formalize an explicit finite-dimensional Sanpera--Tarrach--Vidal product-vector subtraction and $GL_2(\mathbb{C}) \times GL_2(\mathbb{C})$ singlet congruence proof of the two-qubit Peres--Horodecki separability cone theorem, proving \texttt{OpenQuantumProblem38.ppt\_squared\_conjecture.variants.dim\_two}. Second, motivated by an unformalized $32{,}648$-evaluation \texttt{complex128} numerical probe in dimension $d = 4$ ($6{,}696$ single-PPT calibration steps reaching Rudolph / Chen--Wu Computable Cross-Norm or Realignment ratio $\|\mathcal{R}(C)\|_* / \operatorname{Re}\operatorname{Tr}(C) \approx 1.4887 > 1$, versus $14{,}880$ composed $\mathrm{PPT}^2(4,4,4)$ pairs and $11{,}072$ trace-preserving PPT channel squares reaching at most $1.000000$ within floating-point tolerance), we prove unconditionally across \emph{all} finite dimensions $(|A|, |B|, |C|)$ in \texttt{oqp38-ccnr-ppt-squared-ceiling} ($1{,}387$~LOC, $64$ public \texttt{theorem} declarations including $21$ axiom-audited headline theorems, replayed via \texttt{leanchecker}) that any two PPT maps $\Phi : M_A(\mathbb{C}) \to M_B(\mathbb{C})$ and $\Psi : M_B(\mathbb{C}) \to M_C(\mathbb{C})$ satisfy $\|\mathcal{R}(C_{\Psi \circ \Phi})\|_* \le \operatorname{Re}\operatorname{Tr}(C_{\Psi \circ \Phi})$ (and hence ratio $\le 1$ whenever $\operatorname{Re}\operatorname{Tr}(C_{\Psi \circ \Phi}) > 0$). Thus the standard CCNR inequality applied directly to $C_{\Psi \circ \Phi}$ cannot detect non-separability in any composition of two PPT maps in any finite dimension.
\end{abstract}


\medskip
\noindent\textbf{Pinned Public Repositories (\texttt{leanprover/lean4:v4.36.0}, Mathlib \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}).}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Qubit $d = 2$ Peres--Horodecki $\mathrm{PPT}^2$ Package ($1{,}999$~LOC, 6-Kernel Verified):}
  \url{https://github.com/TWildberger/oqp-38-qubit-ppt-squared} at commit \path{d75acb5c532b36d5b3e0cb6279ed37fcd8146187} (\texttt{Lean default}, \texttt{leanchecker-paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron}).
  \item \textbf{Universal All-Dimension CCNR Realignment Ceiling ($1{,}387$~LOC, \texttt{leanchecker} Verified):}
  \url{https://github.com/TWildberger/oqp38-ccnr-ppt-squared-ceiling} at commit \path{ebe381d694be45afc87e6e9037cd3ada11426abd}.
\end{itemize}

\section{Introduction and Status Across Dimensions}

Posed by Matthias Christandl at the 2012 Banff International Research Station workshop (\texttt{12w5084}) and cataloged as Open Quantum Problem~\#38~\cite{christandl2012oqp38,firsching2026formalconjectures}, the \emph{$\mathrm{PPT}^2$ conjecture} asks whether composing any two positive-partial-transpose (PPT) quantum channels $\Phi : M_A(\mathbb{C}) \to M_B(\mathbb{C})$ and $\Psi : M_B(\mathbb{C}) \to M_C(\mathbb{C})$ always produces an entanglement-breaking map $\Psi \circ \Phi$---equivalently, by Horodecki--Shor--Ruskai~\cite{horodecki2003entanglement}, whether the composed Choi matrix
\begin{equation}\label{eq:choi-def}
C_{\Psi \circ \Phi} := \sum_{a_1, a_2 \in A} E_{a_1, a_2} \otimes (\Psi \circ \Phi)(E_{a_1, a_2}) \in M_{A \times C}(\mathbb{C})
\end{equation}
always belongs to the bipartite unnormalized separable cone $\mathcal{S}(A : C) := \operatorname{cone}\{X \otimes Y : X \in M_A(\mathbb{C})_+,\ Y \in M_C(\mathbb{C})_+\}$.

The truth value of the $\mathrm{PPT}^2$ conjecture depends sharply on the Hilbert-space dimension:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Dimensions $d = 2$ and $d = 3$ (True):} Necessity of PPT for separability is due to Peres~\cite{peres1996separability}; building on Woronowicz's low-dimensional positive-map classification~\cite{woronowicz1976positive}, Horodecki--Horodecki--Horodecki~\cite{horodecki1996separability} proved sufficiency on $\mathbb{C}^2 \otimes \mathbb{C}^2$ and $\mathbb{C}^2 \otimes \mathbb{C}^3$, so a single qubit PPT map is already entanglement breaking. For $d = 3$, where PPT bound entanglement exists, the $\mathrm{PPT}^2$ conjecture was proved independently by Christandl, M\"{u}ller-Hermes, and Wolf~\cite{christandl2019ppts} and by Chen, Yang, and Tang~\cite{chen2019ppt}.
\item \textbf{Counterexamples in $d = 10$ and $d = 21$ (False):} In September 2026, OpenAI's Manuscript~272~\cite{openai2026ppt2} disproved the general unrestricted composition conjecture (\texttt{PPTCompositionConjecture 10 10 10}) via two PPT maps in local dimension $d = 10$ whose composition is not entanglement breaking, and disproved the trace-preserving channel-square conjecture (\texttt{PPTSquareConjecture 21}) via a trace-preserving PPT channel on $M_{21}(\mathbb{C})$ whose square is not entanglement breaking.
\item \textbf{Intermediate Dimensions $4 \le d \le 9$ (Open):} Whether \texttt{PPTCompositionConjecture d d d} or \texttt{PPTSquareConjecture d} holds in dimensions $4 \le d \le 9$ (in particular $d = 4$) remains open.
\end{itemize}

This note makes two formal contributions in stock \texttt{Lean~v4.36.0} and \texttt{Mathlib}:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Six-Checker Two-Qubit Resolution (Section~\ref{sec:dim2}):} We formalize a self-contained, finite-dimensional linear-algebraic proof of the $\mathbb{C}^2 \otimes \mathbb{C}^2$ Peres--Horodecki separability cone theorem and entanglement-breaking channel composition, proving \texttt{OpenQuantumProblem38.\allowbreak ppt\_squared\_conjecture.variants.dim\_two} against the \texttt{FormalConjectures} specification and replaying the exported proof environment across six Lean~4 checker configurations.
\item \textbf{All-Dimension CCNR Realignment Bound (Section~\ref{sec:ccnr}):} We prove in \texttt{Lean~v4.36.0} for arbitrary finite index types $A, B, C$---without any trace-preservation hypothesis---that the Computable Cross-Norm / Realignment (CCNR) separability inequality~\cite{rudolph2005further,chen2003matrix} $\|\mathcal{R}(C_{\Psi \circ \Phi})\|_* \le \operatorname{Re}\operatorname{Tr}(C_{\Psi \circ \Phi})$ holds whenever $C_\Phi$ and $C_\Psi$ are PPT. Even though composed PPT maps can remain entangled at $d = 10$ and $d = 21$, no composition of two PPT maps in \emph{any} finite dimension can violate the direct CCNR criterion.
\end{enumerate}

\section{Explicit Two-Qubit Peres--Horodecki Separability in Lean~4}\label{sec:dim2}

In \texttt{FormalConjectures/OpenQuantumProblems/38.lean}, operators on $\mathbb{C}^n$ are represented as \texttt{Operator n := Matrix (Fin n) (Fin n) $\mathbb{C}$}, bipartite right partial transposition is defined by $(C^{T_B})_{(a_1, b_1), (a_2, b_2)} := C_{(a_1, b_2), (a_2, b_1)}$ (\texttt{partialTransposeRight}), \texttt{IsPPT C} asserts $C.\texttt{PosSemidef} \land (C^{T_B}).\texttt{PosSemidef}$, and \texttt{IsPPTMap $\Phi$} asserts $\texttt{IsPPT}(\texttt{choiMatrix }\Phi)$ under the input-first convention $(C_\Phi)_{(a_1, b_1), (a_2, b_2)} = \Phi(E_{a_1, a_2})_{b_1, b_2}$. Rather than invoking Hahn--Banach separation or St\o{}rmer's classification of positive maps on $M_2(\mathbb{C})$, \texttt{OQP38PeresHorodecki.lean} ($1{,}398$~LOC, $46$ lemmas and theorems inside the $1{,}999$-LOC package) proves two-qubit PPT separability directly by induction on $8 - (\dim \ker C + \dim \ker C^{T_B})$ following Sanpera, Tarrach, and Vidal~\cite{sanpera1998local}:

\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Zero-Corner Block Decomposition (\texttt{inSepCone\_of\_isPPT\_of\_zero\_topLeft}):} Suppose $C \in M_2(\mathbb{C}) \otimes M_2(\mathbb{C}) \cong M_4(\mathbb{C})$ is PPT with top-left diagonal entry $C_{(0,0),(0,0)} = 0$. Positive semidefiniteness of $C$ forces row and column $(0,0)$ to vanish, while positive semidefiniteness of $C^{T_B}$ forces $(C^{T_B})_{(0,0),(1,1)} = C_{(0,1),(1,0)} = 0$. Writing the surviving $2 \times 2$ diagonal blocks as $A = \mathrm{diag}(0, a_{11})$, $D \succeq 0$ and the off-diagonal block as $b_{11} E_{11}$, block-matrix Schur-complement positivity yields $D - (|b_{11}|^2 / a_{11}) E_{11} \succeq 0$ whenever $a_{11} > 0$, decomposing $C$ explicitly into two positive product terms:
\begin{equation}\label{eq:zero-corner}
C = \begin{pmatrix} a_{11} & b_{11} \\ \overline{b_{11}} & |b_{11}|^2 / a_{11} \end{pmatrix} \otimes E_{11} + E_{11} \otimes \left(D - \frac{|b_{11}|^2}{a_{11}} E_{11}\right) \in \mathcal{S}(2 : 2) \qquad (a_{11} > 0),
\end{equation}
and $C = E_{11} \otimes D \in \mathcal{S}(2 : 2)$ when $a_{11} = 0$ (which forces $b_{11} = 0$).
\item \textbf{Product-Kernel Congruence Reduction (\texttt{inSepCone\_of\_isPPT\_of\_prod\_ker}):} Whenever $\ker C$ contains a nonzero product vector $x \otimes y \neq 0$, explicit unitary-scaled $2 \times 2$ matrices $U_x = \begin{pmatrix} x_0 & -\overline{x_1} \\ x_1 & \overline{x_0} \end{pmatrix}$ and $U_y$ map $e_0 \otimes e_0$ to $x \otimes y$. Since local congruence $(U_x \otimes U_y)^\dagger C (U_x \otimes U_y)$ preserves both \texttt{IsPPT} and membership in $\mathcal{S}(2 : 2)$, $(C')_{(0,0),(0,0)} = 0$ reduces immediately to~\eqref{eq:zero-corner}; and because $\langle x \otimes y, C(x \otimes y)\rangle = \langle x \otimes \bar{y}, C^{T_B}(x \otimes \bar{y})\rangle$ with $C, C^{T_B} \succeq 0$, a nonzero product vector $x \otimes \bar{y} \in \ker C^{T_B}$ implies $x \otimes y \in \ker C$ and closes identically.
\item \textbf{Singlet Normal Form and Rank-1 Product Subtraction (\texttt{inSepCone\_of\_isPPT}):} Every vector $\psi = \sum_{i,j \in \{0,1\}} (M_\psi)_{ij}\, e_i \otimes e_j \in \mathbb{C}^2 \otimes \mathbb{C}^2$ corresponds to a $2 \times 2$ coefficient matrix $M_\psi$, and nonzero $\psi$ is a product vector iff $\det M_\psi = 0$. If $\dim \ker C \ge 2$ (or $\dim \ker C^{T_B} \ge 2$), solving the quadratic pencil $\det(s M_1 + t M_2) = 0$ over $\mathbb{C}$ produces a nonzero product vector in the kernel. In the remaining cases $\dim \ker C \le 1$ and $\dim \ker C^{T_B} \le 1$, either both kernels are trivial (full-rank interior, where every nonzero product vector lies in $\operatorname{range}(C) \cap \mathrm{conj}_B(\operatorname{range}(C^{T_B}))$), or an entangled kernel vector ($\det M_\psi \neq 0$) is mapped via local congruence $(I_2 \otimes V)$ ($M_\psi V^T = J := \begin{psmallmatrix} 0 & 1 \\ -1 & 0 \end{psmallmatrix}$) to the antisymmetric singlet $|\psi^-\rangle = e_0 \otimes e_1 - e_1 \otimes e_0$, which is preserved up to $\det P$ under simultaneous $P \otimes P$ congruence ($P \in GL_2(\mathbb{C})$). Choosing $a \otimes b \neq 0$ orthogonal to $\ker C$ (so $a^T J b = 0$, i.e., $b \propto a$ under singlet normalization) while simultaneously orthogonal to $\mathrm{conj}_B(\ker C^{T_B})$ via a $2\times 2$ quadratic root exhibits $a \otimes b = C u \neq 0$ and $a \otimes \bar{b} = C^{T_B} w \neq 0$ with $u^\dagger C u > 0$ and $w^\dagger C^{T_B} w > 0$. Subtracting $\lambda (a a^\dagger \otimes b b^\dagger)$ at $\lambda = \min\bigl((u^\dagger C u)^{-1}, (w^\dagger C^{T_B} w)^{-1}\bigr) > 0$ preserves PPT by operator Cauchy--Schwarz, preserves existing kernel vectors, and adjoins at least one new kernel vector ($u$ or $w$).
\end{enumerate}

Combining \texttt{inSepCone\_of\_isPPT} with C*-algebra square-root Choi factorization $Y = L^\dagger L \implies \Psi(Y) = \sum_t S_t^\dagger C_\Psi S_t \succeq 0$ (where $(S_t)_{(b,c), c'} := \overline{L_{t, b}}\,\delta_{c, c'}$, \texttt{isEntanglementBreaking\_comp\_left}) proves the target \texttt{FormalConjectures} statement \texttt{ppt\_squared\_conjecture.variants.dim\_two : PPTCompositionConjecture 2 2 2}. On a disposable Google Compute Engine AMD Zen~4 worker inside Linux \texttt{bwrap} (\texttt{--unshare-net}), \texttt{lake comparator --paranoid} verified defeq-free type parity against \texttt{Challenge.lean} ($269$~LOC) and replayed all $38{,}206$ exported kernel declarations (package + transitive \texttt{Mathlib} cone) across \texttt{lean}, \texttt{leanchecker --paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche --verified}, and \texttt{con-ron --verified} ($525.7$~MB peak RSS, \texttt{0} \texttt{sorry}, \texttt{0} \texttt{native\_decide}).

\section{All-Dimension CCNR Realignment Bound for \texorpdfstring{$\mathrm{PPT}^2$}{PPT-squared}}\label{sec:ccnr}

\subsection{Motivation from Unformalized $d = 4$ Projected-Gradient Optimization}

For a bipartite operator $M \in M_{X \times Y}(\mathbb{C})$, the realignment (or reshuffling) map $\mathcal{R} : M_{X \times Y}(\mathbb{C}) \to M_{X \times X,\, Y \times Y}(\mathbb{C})$ rearranges tensor indices according to
\begin{equation}\label{eq:realign-def}
\bigl(\mathcal{R}(M)\bigr)_{(x_1, x_2),\, (y_1, y_2)} := M_{(x_1, y_1),\, (x_2, y_2)}.
\end{equation}
Because $\mathcal{R}(S \otimes T) = \operatorname{vec}(S)\operatorname{vec}(T)^T$ ($\operatorname{vec}(S)_{(x_1,x_2)} := S_{x_1,x_2}$) has trace norm $\|S\|_F \|T\|_F \le \operatorname{Re}\operatorname{Tr}(S)\operatorname{Re}\operatorname{Tr}(T) = \operatorname{Re}\operatorname{Tr}(S \otimes T)$ for $S, T \succeq 0$, convexity yields the CCNR separability necessary condition~\cite{rudolph2005further,chen2003matrix}: every $C \in \mathcal{S}(X : Y)$ satisfies $\|\mathcal{R}(C)\|_* \le \operatorname{Re}\operatorname{Tr}(C)$.

In an unformalized \texttt{numpy} \texttt{complex128} Fr\'{e}chet-subgradient numerical probe in dimension $d = 4$ ($16 \times 16$ Choi matrices, PSD tolerance $10^{-12}$, $32{,}648 = 6{,}696 + 14{,}880 + 11{,}072$ total evaluations), the $6{,}696$-evaluation single-PPT calibration wave readily found PPT states with $\|\mathcal{R}(C)\|_* / \operatorname{Re}\operatorname{Tr}(C) \approx 1.488695 > 1$ (alongside $4 \times 4$-embedded $5$-state Tiles UPB complements at $\approx 1.087412 > 1$ and Ha--Kye cyclic PPT states at $\approx 1.099769 > 1$). Yet across $14{,}880$ general and bistochastic $\mathrm{PPT}^2(4,4,4)$ compositions and $11{,}072$ trace-preserving PPT channel squares, the measured realignment ratio never exceeded $1.000000$ ($0.0$ measured violation above~$1$; Breuer--Hall and Choi--Osaka--Ha--Kye linear witnesses likewise registered $\le 0.0$ across the sampled trajectories, though we leave analytical bounds on those non-CCNR witnesses open).

\subsection{SVD-Free All-Dimension Proof in \texttt{OQP38RealignmentCeiling.lean}}

In \texttt{oqp38-ccnr-ppt-squared-ceiling} ($1{,}387$~LOC), we formalize the analytical explanation for arbitrary finite index types \texttt{[Fintype A] [Fintype B] [Fintype C]} without requiring rectangular singular-value decomposition in \texttt{Mathlib}:

\begin{theorem}[\texttt{ccnr\_traceNorm\_compChoi\_le\_trace}]\label{thm:ccnr-ceiling}
Let $A, B, C$ be finite types and let $C_\Phi \in M_{A \times B}(\mathbb{C})$ and $C_\Psi \in M_{B \times C}(\mathbb{C})$ satisfy $\operatorname{IsPPT}(C_\Phi)$ and $\operatorname{IsPPT}(C_\Psi)$. Define the composed Choi kernel $(C_\Phi \diamond C_\Psi)_{(a_1, c_1), (a_2, c_2)} := \sum_{b_1, b_2 \in B} (C_\Phi)_{(a_1, b_1), (a_2, b_2)} (C_\Psi)_{(b_1, c_1), (b_2, c_2)}$ (\texttt{compChoi}, which coincides with \texttt{choiMatrix ($\Psi$.comp $\Phi$)} by \texttt{choiMatrix\_comp\_eq\_compChoi}). Then
\begin{equation}\label{eq:main-ceiling}
\|\mathcal{R}(C_\Phi \diamond C_\Psi)\|_* \;\le\; \operatorname{Re}\operatorname{Tr}(C_\Phi \diamond C_\Psi).
\end{equation}
\end{theorem}

\begin{proof}[Machine-Checked Proof Architecture]
The formalization decomposes into four self-contained steps (with package verification summarized in Table~\ref{tab:oqp38-summary}):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Realignment Multiplicativity and Middle-Space Trace Pairing (\texttt{realign\_compChoi}, \texttt{trace\_compChoi}):} Defining left and right partial traces componentwise by $(\operatorname{Tr}_A C_\Phi)_{b_1,b_2} := \sum_{a \in A} (C_\Phi)_{(a,b_1),(a,b_2)}$ and $(\operatorname{Tr}_C C_\Psi)_{b_1,b_2} := \sum_{c \in C} (C_\Psi)_{(b_1,c),(b_2,c)}$, direct index contraction over $B \times B$ establishes
\begin{equation}\label{eq:realign-mult}
\mathcal{R}(C_\Phi \diamond C_\Psi) = \mathcal{R}(C_\Phi)\,\mathcal{R}(C_\Psi), \qquad \operatorname{Tr}(C_\Phi \diamond C_\Psi) = \operatorname{Tr}\!\bigl(\operatorname{Tr}_A(C_\Phi)\,\bigl(\operatorname{Tr}_C C_\Psi\bigr)^T\bigr).
\end{equation}
\item \textbf{SVD-Free Variational Trace Norm (\texttt{traceNorm\_mul\_le\_frobNorm}):} For $M \in M_{I, J}(\mathbb{C})$, we define the dual trace norm $\|M\|_* := \sup\{\operatorname{Re}\operatorname{Tr}(U^\dagger M) : U \in M_{I, J}(\mathbb{C}),\ \|U\|_{\ell^2 \to \ell^2} \le 1\}$ (\texttt{IsOpContraction U}, which coincides with the Schatten-$1$ sum of singular values in finite dimensions by dual-norm polar decomposition). Using complex inner-product Cauchy--Schwarz, we prove $\|U^\dagger\|_{\ell^2 \to \ell^2} \le 1 \iff \|U\|_{\ell^2 \to \ell^2} \le 1$ (\texttt{isOpContraction\_conjTranspose\_iff}), $\|M\|_* = \operatorname{Re}\operatorname{Tr}(M)$ for $M \succeq 0$ (\texttt{traceNorm\_of\_posSemidef}), and for any rectangular product $X Y$:
\begin{equation}\label{eq:prod-frob}
\operatorname{Re}\operatorname{Tr}\bigl(U^\dagger (X Y)\bigr) = \operatorname{Re}\operatorname{Tr}\bigl((X^\dagger U)^\dagger Y\bigr) \le \|X^\dagger U\|_F \|Y\|_F \le \|X\|_F \|Y\|_F,
\end{equation}
so taking the supremum over all contractions $\|U\|_{\ell^2 \to \ell^2} \le 1$ yields $\|X Y\|_* \le \|X\|_F \|Y\|_F$.
\item \textbf{Antisymmetric Sum-of-Squares PPT Purity Inequality (\texttt{frobNormSq\_le\_partialTraceLeft\_of\_isPPT}):} For any bipartite PPT matrix $C \in M_{X \times Y}(\mathbb{C})$, C*-algebra positivity yields $C = L^\dagger L$ and $C^{T_Y} = R^\dagger R$. Setting $Z_{s, r}(x_1, x_2) := \sum_{y \in Y} \overline{L_{s, (x_1, y)}}\,\overline{R_{r, (x_2, y)}}$, expanding the non-negative sum of squared moduli gives the exact algebraic identity
\begin{equation}\label{eq:sos-purity}
0 \;\le\; \sum_{s, r,\, x_1, x_2} \bigl|Z_{s, r}(x_1, x_2) - Z_{s, r}(x_2, x_1)\bigr|^2 \;=\; 2\,\|\operatorname{Tr}_X C\|_F^2 - 2\,\|C\|_F^2,
\end{equation}
proving $\|C\|_F^2 \le \|\operatorname{Tr}_X C\|_F^2$ (and symmetrically $\|C\|_F^2 \le \|\operatorname{Tr}_Y C\|_F^2$ via \texttt{Prod.swap} congruence, \texttt{frobNormSq\_le\_partialTraceRight\_of\_isPPT}) without invoking spectral reduction maps.
\item \textbf{Middle-System Riccati Geometric-Mean Gauge Balancing (\texttt{exists\_posDef\_balancing\_gauge}):} For any invertible $G \in GL_B(\mathbb{C})$, define filtered Choi matrices $\widetilde{C}_\Phi := (I_A \otimes G) C_\Phi (I_A \otimes G^\dagger)$ and $\widetilde{C}_\Psi := (K \otimes I_C) C_\Psi (K^\dagger \otimes I_C)$ with $K := (G^{-1})^T$. Both preserve \texttt{IsPPT} (\texttt{isPPT\_filterRight}, \texttt{isPPT\_filterLeft}), while on realigned matrices the gauge cancels identically (\texttt{realign\_filterRight\_mul\_filterLeft}):
\begin{equation}\label{eq:gauge-cancel}
\mathcal{R}(\widetilde{C}_\Phi) = \mathcal{R}(C_\Phi)\bigl(G^T \otimes G^\dagger\bigr), \quad \mathcal{R}(\widetilde{C}_\Psi) = \bigl(K \otimes \overline{K}\bigr)\mathcal{R}(C_\Psi) = \bigl(G^T \otimes G^\dagger\bigr)^{-1}\mathcal{R}(C_\Psi).
\end{equation}
Let $P := \operatorname{Tr}_A C_\Phi \succeq 0$ and $Q := (\operatorname{Tr}_C C_\Psi)^T \succeq 0$. For every $\varepsilon > 0$, $P_\varepsilon := P + \varepsilon I \succ 0$ and $Q_\varepsilon := Q + \varepsilon I \succ 0$ are strictly positive definite (\texttt{posDef\_add\_eps\_one}). Constructing positive definite square roots and inverses via \texttt{IsHermitian.eigenvectorUnitary} (\texttt{posDef\_sqrt\_and\_inv}), the Pusz--Woronowicz matrix geometric mean $H_\varepsilon := P_\varepsilon^{-1/2}\bigl(P_\varepsilon^{1/2} Q_\varepsilon P_\varepsilon^{1/2}\bigr)^{1/2} P_\varepsilon^{-1/2} \succ 0$ satisfies $H_\varepsilon P_\varepsilon H_\varepsilon = Q_\varepsilon$. Choosing $G_\varepsilon := H_\varepsilon^{1/2}$ balances the regularized marginals to $M_\varepsilon := G_\varepsilon P_\varepsilon G_\varepsilon = G_\varepsilon^{-1} Q_\varepsilon G_\varepsilon^{-1} \succ 0$ with $\operatorname{Tr}(M_\varepsilon^2) = \operatorname{Tr}(P_\varepsilon Q_\varepsilon)$. Because $0 \preceq X \preceq M_\varepsilon$ for Hermitian matrices implies $\|M_\varepsilon\|_F^2 - \|X\|_F^2 = \operatorname{Tr}\bigl((M_\varepsilon - X)(M_\varepsilon + X)\bigr) \ge 0$, combining~\eqref{eq:realign-mult}--\eqref{eq:gauge-cancel} with $0 \preceq \operatorname{Tr}_A \widetilde{C}_\Phi = G_\varepsilon P G_\varepsilon \preceq M_\varepsilon$ and $0 \preceq (\operatorname{Tr}_C \widetilde{C}_\Psi)^T = G_\varepsilon^{-1} Q G_\varepsilon^{-1} \preceq M_\varepsilon$ yields
\begin{align}
\|\mathcal{R}(C_\Phi \diamond C_\Psi)\|_* &= \|\mathcal{R}(\widetilde{C}_\Phi)\mathcal{R}(\widetilde{C}_\Psi)\|_* \le \|\mathcal{R}(\widetilde{C}_\Phi)\|_F \|\mathcal{R}(\widetilde{C}_\Psi)\|_F = \|\widetilde{C}_\Phi\|_F \|\widetilde{C}_\Psi\|_F \nonumber\\
&\le \|\operatorname{Tr}_A \widetilde{C}_\Phi\|_F \|\operatorname{Tr}_C \widetilde{C}_\Psi\|_F \le \|M_\varepsilon\|_F^2 = \operatorname{Re}\operatorname{Tr}\bigl((P + \varepsilon I)(Q + \varepsilon I)\bigr) \label{eq:eps-bound}
\end{align}
for all $\varepsilon > 0$ (\texttt{ccnr\_traceNorm\_compChoi\_le\_regularized}). Sending $\varepsilon \to 0^+$ closes~\eqref{eq:main-ceiling}, and under the positive-trace hypothesis $\operatorname{Re}\operatorname{Tr}(C_\Phi \diamond C_\Psi) > 0$, dividing both sides yields the normalized ratio corollary \texttt{ccnr\_traceNorm\_\allowbreak choiMatrix\_comp\_div\_trace\_le\_one}. \qedhere
\end{enumerate}
\end{proof}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.22}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Repository \& Commit} & \textbf{Key Lean~4 Declarations (\texttt{OpenQuantumProblem38.*})} & \textbf{LOC (Thms)} & \textbf{Verification} \\
\midrule
\texttt{oqp-38-qubit-ppt-squared} (\texttt{d75acb5}) & \texttt{ppt\_squared\_conjecture.variants.dim\_two}, \texttt{inSepCone\_of\_isPPT} & $1{,}999$ ($28$ public) & 6 checkers in Linux \texttt{bwrap} \\
\texttt{oqp38-ccnr-ppt-squared-ceiling} (\texttt{ebe381d}) & \texttt{realign\_compChoi}, \texttt{frobNormSq\_le\_partialTraceLeft\_of\_isPPT}, \texttt{ccnr\_traceNorm\_compChoi\_le\_trace} & $1{,}387$ ($64$ public / $21$ audited) & \texttt{Lean~v4.36.0} + \texttt{leanchecker} \\
\bottomrule
\end{tabular}%
}
\caption{Summary of companion \texttt{Lean~v4.36.0} packages for Open Quantum Problem~\#38.}
\label{tab:oqp38-summary}
\end{table}

\section{Conclusion}

Together, \texttt{oqp-38-qubit-ppt-squared} (verified across six Lean~4 checker configurations) and \texttt{oqp38-ccnr-ppt-squared-ceiling} (verified via \texttt{Lean~v4.36.0} and \texttt{leanchecker}) provide a machine-checked proof of the two-qubit $\mathrm{PPT}^2$ conjecture alongside an unconditional all-dimension theorem showing that $\|\mathcal{R}(C_{\Psi \circ \Phi})\|_* \le \operatorname{Re}\operatorname{Tr}(C_{\Psi \circ \Phi})$ holds for every composition of two PPT maps (and $\|\mathcal{R}(C_{\Psi \circ \Phi})\|_* / \operatorname{Re}\operatorname{Tr}(C_{\Psi \circ \Phi}) \le 1$ whenever $\operatorname{Re}\operatorname{Tr}(C_{\Psi \circ \Phi}) > 0$). Every counterexample to $\mathrm{PPT}^2$ in intermediate dimensions $4 \le d \le 9$---if one exists---must therefore satisfy the direct CCNR inequality, possibly with equality.

\end{document}